\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=23mm,vmargin=25mm]{geometry}
\usepackage{microtype,xcolor}
\usepackage{hyperref}
\hypersetup{pdftitle={Small witnesses for eventual Erdos--Straus binomial divisibility},pdfauthor={Matěj Kripner, Václav Rozhoň, Robert Šámal, Martin Šindelář, Adrián Zámečník}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\title{Small witnesses for eventual Erd\H{o}s--Straus binomial divisibility\thanks{This work was produced within the Bolzano project (\url{https://bolzano.app}), using AI systems for mathematical research and manuscript preparation. The listed authors contributed to the project and the preparation of this release. The manuscript received only limited human checking.}}
\author{Mat\v{e}j Kripner \qquad V\'aclav Rozho\v{n} \qquad Robert \v{S}\'amal\\[0.4em]
Martin \v{S}indel\'a\v{r} \qquad Adri\'an Z\'ame\v{c}n\'ik}
\date{}

\definecolor{BolzanoInk}{HTML}{24445C}
\hypersetup{colorlinks=true,linkcolor=BolzanoInk,citecolor=BolzanoInk,
  urlcolor=BolzanoInk,pdfauthor={Matěj Kripner, Václav Rozhoň, Robert Šámal, Martin Šindelář, Adrián Zámečník},pdflang={en-US}}
\let\BolzanoBibliography\thebibliography
\renewcommand{\thebibliography}[1]{\BolzanoBibliography{#1}\raggedright}
\begin{document}
\maketitle
\begin{abstract}
Erd\H{o}s and Straus asked whether, for each fixed $n\ge2$, every
sufficiently large integer $m$ admits $1\le k\le m-n$ with
$\binom{n+k}{n}\mid\binom{m+k}{k}$. We prove that it does; previously
this was known only for a set of $m$ of density one. The witness can
be taken with $k=O_{n,\varepsilon}(m^\varepsilon)$ for every
$\varepsilon>0$: a factorial identity reduces the problem to finding a
small value of a fixed polynomial coprime to $\binom mn$, which an
elementary sieve provides. Conversely, the least witness is at least
logarithmic in $m$ along an infinite sequence.
\end{abstract}

\section{Introduction}
\subsection{Background and the source problem}
For positive integers $n,k$, write
$A(n,k)=(n+1)\cdots(n+k)$. Comparing two such products is easy
in size but difficult in divisibility: increasing every factor does not
ensure that the larger product contains the prime powers of the smaller
one. Erd\H{o}s and Straus asked how much freedom in the common length
$k$ suffices to obtain $A(n,k)\mid A(m,k)$ \cite{ES}. Since
\[
 \frac{A(m,k)}{A(n,k)}
 =\frac{\binom{m+k}{k}}{\binom{n+k}{n}},
\]
their question has a binomial formulation. The restriction $k\le m-n$
keeps the two intervals disjoint. Without it, the factorial identity
$A(m,k)/A(n,k)=A(n+k,m-n)/A(n,m-n)$ provides easy, potentially very
large witnesses. The following is the fixed-$n$ question in
\cite[\S1, p.~66, (1.4)]{ES}; it is also restated in
\cite[Appendix C.5.1]{FAR}.

\begin{question}[{Erd\H{o}s--Straus, \cite[\S1, (1.4)]{ES}}]
For a fixed integer $n\ge2$, does every sufficiently large integer $m$
admit an integer $k$ satisfying
\begin{equation}\label{eq:target}
 1\le k\le m-n,
 \qquad \binom{n+k}{n}\mid\binom{m+k}{k}?
\end{equation}
If not, what is the density of the integers admitting such a witness?
\end{question}

\begin{definition}
For $n\ge2$, let $G_n$ be the set of integers $m>n$ for which
\eqref{eq:target} has a solution. The natural density of a set
$S\subseteq\N$, when it exists, is
$\lim_{X\to\infty}|S\cap[1,X]|/X$. Its natural lower density is
$\liminf_{X\to\infty}|S\cap[1,X]|/X$.
\end{definition}

There are two substantially different parameter regimes. When $m/n$
is bounded and $k$ is at least a fixed positive multiple of $n$,
Erd\H{o}s and Straus prove that no solutions exist once $n$ is large
enough \cite[Theorem 2.1]{ES}. The question above instead keeps $n$
fixed and lets $m$ tend to infinity. The best previous result in this
regime is the density-one theorem of Zheng, Zhang, Avigad, Tetali and
Welleck \cite[Theorem C.5.1]{FAR}, whose authors state that
``whether all large $m$ lie in $G_n$ remains open''
\cite[Remark C.5.2]{FAR} and note that their proof gives no bound for
the least admissible $k$.

\subsection{Main results}
We answer the first part of the question affirmatively: for every
fixed $n\ge2$, the set $G_n$ contains every sufficiently large integer,
so the density question becomes moot. More precisely:
\begin{enumerate}
\item Proposition~\ref{prop:witness} gives, for every $m>n$, a positive
 $k$ with $\binom{n+k}{n}\mid\binom{m+k}{k}$ and
 $k\le n!((n+1)^{2\omega(\binom mn)}+1)$, where $\omega$ counts distinct
 prime factors.
\item Theorem~\ref{thm:eventual} gives an explicit threshold above which
 this witness lies in $[1,m-n]$, and Corollary~\ref{cor:subpoly} shows
 that it is $O_{n,\varepsilon}(m^{\varepsilon})$ for every
 $\varepsilon>0$.
\item Theorem~\ref{thm:lower} shows that the least witness is
 at least $(\log m)/\log 16-n+2$ along an infinite sequence of $m$, while it equals one on
 another infinite sequence. Thus no fixed finite list of lengths serves
 all large $m$.
\end{enumerate}
The asymptotic assertions keep $n$ fixed; their constants need not be
uniform as $n$ grows. Since the constructed $k$ is a positive multiple
of $n!$ and is $o(m)$, it eventually satisfies even $1<k<m-n$, so
endpoint conventions do not matter. We make no assertion about the
boundary case $k=m-n$ discussed below.

\subsection{Related work}
\emph{The Erd\H{o}s--Straus problem and its boundary case.}
The immediate predecessor is \cite[Appendix~C.5]{FAR}. There one
chooses a length $k$ for which $\binom{n+k}{n}$ has no small prime
factor and then identifies a periodic set of $m$ for which that length
works; varying this construction makes the density of the covered set
tend to one. An infinite exceptional set can have density zero, so this
cannot by itself establish eventual existence. The argument below
instead starts with an arbitrary $m$ and chooses $k$ to avoid the prime
factors of an integer determined by that $m$.
The boundary specialization $m=n+k$ asks, for each $n$, for a length
$k$ with $\binom{n+k}{n}\mid\binom{n+2k}{k}$. Ulas, with an appendix by
Schinzel, studies this question and gives computational witnesses
through $n=20$ \cite[Question 1.1 and \S2]{Ulas}. It is Erd\H{o}s
Problem~389 \cite{Bloom389}: in its notation, a block
$a(a+1)\cdots(a+k-1)$ must divide the immediately following block
$(a+k)\cdots(a+2k-1)$, and $a=n+1$ gives precisely $m=n+k$. The
freedom to choose a short $k$ for a prescribed large $m$ is essential
to our argument, which therefore does not resolve Problem~389. Further
divisibility questions of this kind are collected by Erd\H{o}s and
Graham \cite{EG80}.

\emph{Arithmetic of products of consecutive integers.}
The study of prime factors of blocks of consecutive integers goes back
to the Sylvester--Schur theorem that a product of $k$ consecutive
integers exceeding $k$ has a prime factor larger than $k$; Erd\H{o}s
gave an elementary proof \cite{Erdos34}. Erd\H{o}s and Selfridge
proved that such a product is never a perfect power \cite{ErdosSelfridge}.
These results concern the prime factorization of a single block, while
\eqref{eq:target} compares two blocks of the same length.

\emph{Divisibility of binomial coefficients.}
Prime-power divisibility of binomial coefficients is classically
expressed through base-$p$ digits: Kummer's theorem counts carries
\cite{Kummer}, while Lucas's theorem gives binomial residues digit by
digit; see Granville \cite[\S1]{Granville} for a survey. Erd\H{o}s,
Graham, Ruzsa and Straus used such digit arguments to study which small
primes divide $\binom{2M}{M}$ \cite{EGRS}. Harborth proved that
$\binom{M}{j}$ is divisible by $M(M-1)\cdots(M-h+1)$, for fixed $h$,
for almost all entries of Pascal's triangle \cite{Harborth}; see also
the discussion following (5) in \cite{Pom15}. Pomerance proves that,
for each fixed positive $j$, $M+j$ divides $\binom{2M}{M}$ for a set of
$M$ of density one \cite[Theorem 2]{Pom15}, and later obtains
density-one divisibility $\binom{M+j}{j}\mid\binom{2M}{M}$
simultaneously for $1\le j\le\exp(0.8\sqrt{\log M})$
\cite[Theorems 1 and 2]{Pom26}. Sothanaphan's account of the proof of
Erd\H{o}s Problem~728 gives another recent use of central-binomial
divisibility, producing factorial divisibilities with logarithmic gaps
\cite[Theorem 1]{Soth}. These results select suitable values of the
row parameter and have a different dividend from \eqref{eq:target};
they do not supply a witness for each prescribed sufficiently large
$m$. The existence proof below avoids a simultaneous comparison of all
prime-power valuations altogether: coprimality lets a factorial
identity do that work.

\emph{Sieving a polynomial.}
The remaining sieve problem resembles Jacobsthal's problem of finding a
short interval containing an integer coprime to a prescribed integer,
studied by Erd\H{o}s and Iwaniec \cite{ErdosJacobsthal,Iwaniec}. For
integers with at most $r$ distinct prime factors, a recent OpenAI
preprint reports that every interval of length
$O(r^2/(\log\log(3r))^2)$ contains a coprime integer
\cite[Theorem 1.1]{OAIJacobsthal}. That problem excludes one residue
class per prime; the polynomial below may exclude several. Kalmynin
and Konyagin study a polynomial analogue, giving lower bounds for the
length of a shifted polynomial sequence containing no value coprime to
a primorial \cite[Theorem 1]{KK}; this is complementary to finding a
small permitted argument of a fixed polynomial. No Jacobsthal estimate
is used as an input: a direct inclusion--exclusion bound suffices for
the fixed-$n$ conclusion, and no novelty is claimed for the sieve
itself.

\subsection{Proof ideas}
The useful cancellation identity is
\[
 \binom{m+k}{k}\binom mn
 =\binom{n+k}{n}\binom{m+k}{n+k}.
\]
Thus it is enough to make the prospective divisor coprime to
$N=\binom mn$. This is only a sufficient condition, but it replaces
all valuation inequalities by avoidance of finitely many primes.
Taking $k=n!t$ clears the denominators in
\[
 \binom{n+k}{n}=F_n(t),\qquad
 F_n(t)=\prod_{j=1}^n\left(1+\frac{n!}{j}t\right)\in\Z[t].
\]
The constant term $F_n(0)=1$ guarantees that no prime forbids every
residue class. The degree bounds the number of forbidden classes by
$n$. If $r=\omega(N)$, inclusion--exclusion counts the permitted
integers up to $T$ with main term at least $T/(n+1)^r$ and error
at most $(n+1)^r$. Taking $T>(n+1)^{2r}$ therefore works regardless
of the sizes of the primes. For example, at $n=2$ the progression is
$k=2t$ and the polynomial is $(1+2t)(1+t)$.

An exponential bound in $r$ suffices because $C^{\omega(N)}=O_{C,\delta}
(N^\delta)$ for every fixed $C>1$ and $\delta>0$, whereas
$N\le m^n$. The resulting witness is smaller than every fixed
positive power of $m$, and consequently fits in the permitted interval.
The lower bound reverses the arithmetic strategy. When $m$ is a
multiple of a sufficiently large prime power $p^a$ and $k<p^a$,
$\binom{m+k}{k}\equiv1\pmod p$. Choosing $m$ as the square of
$\lcm(1,\ldots,x)$ enforces this simultaneously for all primes up
to $x$, excluding every $k\le x-n$. Since this $m$ grows at most
exponentially in $x$, the excluded lengths have logarithmic size in
$m$.

\emph{Organization.} Section~2 proves the coprimality
criterion and the polynomial sieve, Section~3 derives
eventual existence and the subpolynomial bound, and
Section~4 proves the lower bound for the least witness.

\section{A coprimality criterion and a polynomial sieve}
For a positive integer $N$, let $\omega(N)$ denote the number of distinct
prime divisors, with $\omega(1)=0$. Let $\pi(x)$ count the primes at most $x$.

\begin{lemma}\label{lem:coprime}
Let $m\ge n\ge1$ and $k\ge0$ be integers. If
\[
 \gcd\left(\binom{n+k}{n},\binom mn\right)=1,
\]
then $\binom{n+k}{n}\mid\binom{m+k}{k}$.
\end{lemma}
\begin{proof}
The factorial definitions give the identity
\begin{equation}\label{eq:factorial}
 \binom{m+k}{k}\binom mn
 =\frac{(m+k)!}{k!n!(m-n)!}
 =\binom{n+k}{n}\binom{m+k}{n+k}.
\end{equation}
The last factor is an integer. Thus $\binom{n+k}{n}$ divides the product
on the left. Coprimality with its second factor permits cancellation
by Euclid's lemma.
\end{proof}

The next lemma avoids the prime factors of an arbitrary integer without
requiring any estimate for the distribution of primes.

\begin{lemma}[Polynomial avoidance]\label{lem:sieve}
Let $F\in\Z[t]$ have degree $d\ge1$ and $F(0)=1$. For each positive integer
$N$, there is an integer $t$ such that
\begin{equation}\label{eq:avoid}
 1\le t\le(d+1)^{2\omega(N)}+1,
 \qquad \gcd(F(t),N)=1.
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathcal P$ be the set of primes dividing $N$, and put
$r=|\mathcal P|$. For $p\in\mathcal P$, let $\rho(p)$ be the number of
roots of $F$ in $\Z/p\Z$. The reduced polynomial is nonzero because
its constant term is one. A polynomial of degree at most $d$ over a
field has at most $d$ roots, by successive division by its distinct
linear root factors. Hence $\rho(p)\le d$, and the fact that zero
is not a root also gives $\rho(p)\le p-1$. Consequently
\begin{equation}\label{eq:density}
 1-\frac{\rho(p)}p\ge\frac1{d+1}.
\end{equation}
Indeed, if $p\le d+1$, the left side is at least $1/p$; if $p>d+1$,
it is at least $1-d/p>1/(d+1)$.

For $A\subseteq\mathcal P$, put $q_A=\prod_{p\in A}p$ and
$\rho_A=\prod_{p\in A}\rho(p)$, using empty products equal to one.
The Chinese remainder theorem implies that $q_A\mid F(t)$ holds in
exactly $\rho_A$ residue classes modulo $q_A$. A residue class contains
$T/q_A$ integers in $[1,T]$ with error of absolute value at most one.
Thus, for positive integer $T$,
\[
 \#\{1\le t\le T:q_A\mid F(t)\}
 =\frac{\rho_A T}{q_A}+E_A,
 \qquad |E_A|\le\rho_A.
\]
For $A=\varnothing$ the count is exactly $T$, so $E_A=0$ is allowed.
Inclusion--exclusion now yields
\begin{align}
 S(T)&:=\#\{1\le t\le T:\gcd(F(t),N)=1\}\notag\\
 &=T\prod_{p\in\mathcal P}\left(1-\frac{\rho(p)}p\right)+E,
 & |E|&\le\prod_{p\in\mathcal P}(1+\rho(p))\le(d+1)^r.
 \label{eq:sieve-count}
\end{align}
Together with \eqref{eq:density}, this gives
$S(T)\ge T/(d+1)^r-(d+1)^r$. At
$T=(d+1)^{2r}+1$ the right side is $(d+1)^{-r}>0$.
The integer count $S(T)$ is therefore positive. Empty products give
the same conclusion when $N=1$.
\end{proof}

\begin{lemma}\label{lem:omega}
For $C>1$, $\delta>0$ and positive integer $N$,
\begin{equation}\label{eq:omega}
 C^{\omega(N)}\le C^{\pi(C^{1/\delta})}N^\delta.
\end{equation}
\end{lemma}
\begin{proof}
Set $R=C^{1/\delta}$. In the product
$C^{\omega(N)}=\prod_{p\mid N}C$, primes at most $R$ contribute at
most $C^{\pi(R)}$. For each remaining prime, $C<p^\delta$.
The product of any subset of the distinct prime divisors of $N$ is
at most $N$, so their contribution is at most $N^\delta$.
\end{proof}

\section{Eventual existence and small witnesses}
The arithmetic progression $k=n!t$ makes the divisor in
\eqref{eq:target} an integral polynomial with constant term one.
This permits Lemma~\ref{lem:sieve} to be applied with
$N=\binom mn$.

\begin{proposition}\label{prop:witness}
For all integers $m>n\ge2$, there exists a positive multiple $k$ of $n!$
such that
\begin{equation}\label{eq:witness}
 \binom{n+k}{n}\mid\binom{m+k}{k},
 \qquad k\le n!\left((n+1)^{2\omega(\binom mn)}+1\right).
\end{equation}
This assertion alone imposes no upper bound $m-n$ on $k$.
\end{proposition}
\begin{proof}
Define
\begin{equation}\label{eq:Fn}
 F_n(t)=\prod_{j=1}^n\left(1+\frac{n!}{j}t\right).
\end{equation}
Each $j$ divides $n!$, so $F_n\in\Z[t]$, its degree is $n$, and
$F_n(0)=1$. For nonnegative integer $t$, multiplication of the factors
gives
\[
 F_n(t)=\frac{(n!t+1)\cdots(n!t+n)}{n!}
 =\binom{n+n!t}{n}.
\]
Lemma~\ref{lem:sieve} produces a positive $t$ at most
$(n+1)^{2\omega(\binom mn)}+1$ for which $F_n(t)$ is coprime to
$\binom mn$. Put $k=n!t$ and apply Lemma~\ref{lem:coprime}.
\end{proof}

\begin{theorem}\label{thm:eventual}
For $n\ge2$, define
\begin{equation}\label{eq:threshold}
 B_n=(n+1)^{4n},\qquad D_n=(n+1)^{2\pi(B_n)},\qquad
 M_n=\max\{4(n!D_n)^2,\,2(n+n!)\}.
\end{equation}
Every integer $m\ge M_n$ belongs to $G_n$.
\end{theorem}
\begin{proof}
The threshold exceeds $n$. Set $N=\binom mn$. Apply
Lemma~\ref{lem:omega} with $C=(n+1)^2$ and $\delta=1/(2n)$.
Since $C^{1/\delta}=B_n$, it gives
$(n+1)^{2\omega(N)}\le D_nN^{1/(2n)}$. Also $N\le m^n$.
The witness furnished by Proposition~\ref{prop:witness} therefore satisfies
\begin{equation}\label{eq:sqrt}
 k\le n!D_n\sqrt m+n!.
\end{equation}
The first condition in \eqref{eq:threshold} implies
$n!D_n\sqrt m\le m/2$, and the second gives
$n!\le m/2-n$. Substitution in \eqref{eq:sqrt} proves $k\le m-n$.
Positivity and divisibility follow from Proposition~\ref{prop:witness}.
\end{proof}

\begin{remark}
The word ``eventual'' is necessary: $m=n+1$ never belongs to $G_n$.
The only permitted value is $k=1$, which would require $n+1$ to divide
$n+2$. This fails for $n\ge2$. The threshold in
Theorem~\ref{thm:eventual} gives a finite interval containing all
exceptions; it does not identify those exceptions.
\end{remark}

\begin{corollary}\label{cor:subpoly}
For fixed $n\ge2$ and $\varepsilon>0$, a constant $K_{n,\varepsilon}$
exists such that each $m>n$ has a positive divisibility witness
$k\le K_{n,\varepsilon}m^\varepsilon$. If $m\ge M_n$, the witness can
simultaneously be chosen in $[1,m-n]$.
\end{corollary}
\begin{proof}
In Lemma~\ref{lem:omega}, take $C=(n+1)^2$ and $\delta=\varepsilon/n$.
Writing $A_{n,\varepsilon}=(n+1)^{2\pi((n+1)^{2n/\varepsilon})}$ gives
\[
 (n+1)^{2\omega(\binom mn)}
 \le A_{n,\varepsilon}\binom mn^{\varepsilon/n}
 \le A_{n,\varepsilon}m^\varepsilon.
\]
Every witness selected by the construction in
Proposition~\ref{prop:witness} obeys this bound and the bound used
in Theorem~\ref{thm:eventual}. Thus one can take
$K_{n,\varepsilon}=n!(A_{n,\varepsilon}+1)$, with both conclusions
holding for the same selected witness.
\end{proof}

\begin{example}
For $n=2$, the polynomial is $F_2(t)=(1+2t)(1+t)$.
At $m=10$, $\binom{10}{2}=45$. The choices $t=1,2$ give values
$6,15$, which are not coprime to $45$; $t=3$ gives $28$, which is.
Thus $k=6\le10-2$ is an admissible witness, and indeed
$\binom82=28$ divides $\binom{16}6=8008$.
The sieve guarantees the existence of such a choice; its general
upper bound is not intended to be close to the first successful $t$.
\end{example}

\section{Lower bounds for the least witness}
\begin{definition}
For integers $m>n\ge2$, define
\[
 \kappa_n(m)=\min\left\{k\in\Z_{\ge1}:\binom{n+k}{n}\mid\binom{m+k}{k}\right\}.
\]
Proposition~\ref{prop:witness} ensures that this minimum exists.
For $m\ge M_n$, it is also the least witness in the original permitted
interval. Write $L_s=\lcm(1,\ldots,s)$, and use natural logarithms.
For a prime $p$, $v_p(r)$ denotes the exponent of $p$ in a positive integer $r$.
\end{definition}

\begin{lemma}\label{lem:congruence}
If $p$ is prime, $p^a\mid m$ with $a\ge1$, and $0\le k<p^a$, then
$\binom{m+k}{k}\equiv1\pmod p$.
\end{lemma}
\begin{proof}
The case $k=0$ is immediate. For $1\le j\le k$, write
$j=p^{b_j}u_j$ with $p\nmid u_j$. Since $j<p^a$, we have $b_j<a$,
and $m/p^{b_j}$ is divisible by $p$. The integer products
\[
 U=\prod_{j=1}^ku_j,\qquad
 V=\prod_{j=1}^k\left(u_j+\frac m{p^{b_j}}\right)
\]
satisfy $U\binom{m+k}{k}=V$ by the product formula for the binomial
coefficient. Each factor of $V$ equals the corresponding factor of
$U$ modulo $p$. Thus $V\equiv U\pmod p$, and cancellation of the
nonzero residue $U$ gives the conclusion.
\end{proof}

\begin{lemma}\label{lem:lcm}
For every integer $s\ge1$, $L_s\le4^{s-1}$.
\end{lemma}
\begin{proof}
For $s\ge2$, put $u=\lceil s/2\rceil$ and $v=\lfloor s/2\rfloor$.
First, $L_s/L_u$ divides $\binom sv$. To prove this, let $p$ divide
that quotient and let $a$ be maximal with $p^a\le s$. Then
$p^a>u$ and $p^{a-1}\le s/p\le s/2\le u$. Hence $p$ occurs in
$L_s/L_u$ to exponent exactly one. Counting multiples of $p^j$ in each
factorial gives $v_p(r!)=\sum_{j\ge1}\lfloor r/p^j\rfloor$, and hence
\[
 v_p\left(\binom sv\right)
 =\sum_{j\ge1}\left(
 \left\lfloor\frac s{p^j}\right\rfloor-
 \left\lfloor\frac u{p^j}\right\rfloor-
 \left\lfloor\frac v{p^j}\right\rfloor\right).
\]
Each term is nonnegative since $s=u+v$. The term at $j=a$ is one,
because $u,v<p^a\le s<2p^a$. Thus every prime factor of the squarefree
quotient $L_s/L_u$ divides $\binom sv$, proving the assertion.

We now induct on $s$, starting with $L_1=1$. If $s=2v$, then $u=v$,
so the asserted divisibility and the binomial theorem imply
$L_s\le4^{v-1}2^{2v}=4^{s-1}$. If $s=2v+1\ge3$, then $u=v+1$.
The two equal central coefficients $\binom sv$ and $\binom s{v+1}$
have sum at most $2^s$, so $\binom sv\le2^{s-1}$. Consequently
$L_s\le4^{u-1}2^{s-1}=4^{s-1}$, completing the induction.
\end{proof}

\begin{proposition}\label{prop:progression}
Fix integers $n\ge2$ and $K\ge1$. Every positive multiple $m$ of
$L_{K+n}^2$ satisfies $m>n$ and $\kappa_n(m)>K$. In particular,
the set of such $m>n$ with $\kappa_n(m)>K$ has natural lower density
at least $L_{K+n}^{-2}$.
\end{proposition}
\begin{proof}
Put $x=K+n$. Since $x\mid L_x$, we have $m\ge x^2>n$.
For a prime $p\le x$, let $e\ge1$ satisfy $p^e\le x<p^{e+1}$.
Then $p^{2e}\mid m$ and $p^{2e}\ge p^{e+1}>x$.
Lemma~\ref{lem:congruence} therefore gives
$\binom{m+k}{k}\equiv1\pmod p$ for every $1\le k\le K$.
On the other hand, $\binom{n+k}{n}>1$ and every one of its prime factors
is at most $n+k\le x$, as follows from
$\binom{n+k}{n}n!k!=(n+k)!$. The two binomial coefficients are
coprime; the first cannot divide the second. This excludes every
$k\le K$. Finally, the number of positive multiples of $L_x^2$
up to $X$ is $\lfloor X/L_x^2\rfloor$. Dividing by $X$ and taking
the lower limit proves the density claim.
\end{proof}

\begin{remark}
For a fixed $K$, every sufficiently large member of the progression in
Proposition~\ref{prop:progression} nevertheless belongs to $G_n$ by
Theorem~\ref{thm:eventual}. Its admissible witnesses then lie above $K$.
Thus eventual existence requires the witness length to vary with $m$.
\end{remark}

\begin{theorem}\label{thm:lower}
For fixed $n\ge2$ and integers $x\ge n+1$, let $m_x=L_x^2$.
Then $m_x\to\infty$ and
\begin{equation}\label{eq:lower}
 \kappa_n(m_x)\ge x-n+1
 \ge\frac{\log m_x}{\log16}-n+2.
\end{equation}
Consequently
\[
 \limsup_{m\to\infty}\frac{\kappa_n(m)}{\log m}\ge\frac1{\log16},
 \qquad
 \liminf_{m\to\infty}\frac{\kappa_n(m)}{\log m}=0.
\]
Both limits range over integers $m>n$. Thus a uniform
$o(\log m)$ upper bound for positive witnesses is impossible.
\end{theorem}
\begin{proof}
Since $L_x\ge x$, the integers $m_x$ tend to infinity.
Proposition~\ref{prop:progression} with $K=x-n$ gives
$\kappa_n(m_x)>x-n$. Integrality gives the first inequality
in \eqref{eq:lower}. Lemma~\ref{lem:lcm} implies
$m_x\le16^{x-1}$, and hence
$x\ge1+\log m_x/\log16$. This proves the second inequality.
Division by $\log m_x$ gives the stated lower bound for the limit superior.
The sequence $m_x$ need not be strictly increasing; its divergence to
infinity is all that this limit argument uses.

For the limit inferior, choose $m=(n+1)q-1$ with integer $q\ge2$.
Then $m>n$, $1\le m-n$, and
\[
 \binom{n+1}{n}=n+1\mid m+1=\binom{m+1}{1}.
\]
Thus $\kappa_n(m)=1$ on an infinite progression. The corresponding
ratios tend to zero, and all ratios are nonnegative, proving the
limit-inferior assertion. A uniform $o(\log m)$ bound would contradict
the positive limit superior. Finally, $m_x\ge M_n$ for sufficiently
large $x$, so these lower bounds then concern witnesses that also
exist in $[1,m_x-n]$.
\end{proof}

\section{Concluding remarks}
The bounds leave a considerable gap between logarithmic growth along
a sequence and a subpolynomial uniform upper bound. Determining the
maximal order of the least witness remains a quantitative problem.
The explicit threshold in \eqref{eq:threshold} is a consequence of a
coarse prime-factor estimate and is not asserted to be close to optimal.
Since the constructed witness is a positive multiple of $n!$ and is
$o(m)$, it also satisfies $1<k<m-n$ for sufficiently large $m$.
Thus endpoint conventions in the original interval do not affect
the eventual conclusion.

\end{document}